%% file: main.tex
\documentclass[11pt]{article}
\input{preamble}
\title{Local Indistinguishability and\\Unbounded Global Stability Gaps}
\author{Chunqing Liu \and Chuyu Liu}
\date{December 30, 2026}
\begin{document}
\maketitle
\begin{abstract}
We study how much local information is needed to determine the stability of common recovery from normalized subset averages. In binary direction systems, the indexed zero-sum relations on at most four labels characterize all linear observation laws of depth at most two, including the target value. Nevertheless, collecting the isomorphism types of all small restrictions, even with their full recovery behavior at every depth, loses essential global information. For \(h,j\ge0\), we construct two bijective relabelings of the same \(N=6(h+j+2)+3\) nonzero directions whose restrictions to at most \(d=3h+1\) labels admit a multiplicity-preserving pairing by two ambient linear automorphisms. Both systems have global recovery depth two. Their exact optimal common coefficient norms have ratio \(R=2j+3\), and \(N=2d+3R+4\). Both are rigid under compatible additive morphisms. Hence no fixed multiplicative approximation to the global optimal norm is determined by all such restricted data, even when the restrictions contain a proportion of the directions arbitrarily close to one half from below. The conclusion is confined to this common recovery model and does not assert an optimal reconstruction threshold for ordinary graphs.
\end{abstract}


\section{Introduction}
A collection of local observations can be remarkably informative without determining a global quantity. In reconstruction theory, the multiset of induced subgraphs of a fixed order often determines important graph invariants; in other cases it does not even determine the graph. Here the global quantity is not an ordinary graph invariant, but the cost of a single exact numerical rule that must work for either of two observation systems.

For finite binary systems, our earlier work~\cite{P1} relates the first feasible recovery depth to the shortest odd relation. It also separates the optimum cost from Cayley adjacency spectra. Subsequently, in~\cite{P2} we considered two systems with a common coefficient vector and derived a signed-flow formula for the common optimum. A specific family of marked binary directions has an exact price governed by the lengths of two directed paths. We use that priced family, not just its underlying graph, to pose a new local-to-global question: does the optimal common price become determined if every sufficiently large small restriction is supplied, including its recovery behavior at every depth?

The answer is negative in a particularly strong sense. The marginal direction sets need not merely be isospectral; they can be literally equal. The two markings in our pair share the same local data because every small carrier in the first can be matched with a carrier of the same size in the second by a common relabeling and two ambient linear automorphisms. The matching works simultaneously at every query depth. The global common costs, however, are different by an unbounded factor, and neither system can be reduced to fewer directions by compatible additive maps in both directions.

For the constructed family the exact relation between the number of directions \(N\), retained carrier size \(d\), and ratio \(R\) is
\begin{equation}\label{eq:trade}
 N=2d+3R+4,\qquad d\equiv1\pmod 3,\quad R\ge3\text{ odd}.
\end{equation}
One can retain all restrictions up to sizes arbitrarily close to \(N/2\) from below and still have no universal constant-factor estimate. Local information here refers to restrictions up to isomorphism, with multiplicities; it does not include their common global labels or incidence among carriers. We give an exact description of the information that suffices at depth two and construct a pair indistinguishable by small restrictions. The mechanism matching the restrictions is a missing-color involution, strengthened by a binary shear.

\section{Observation laws and restricted systems}\label{sec:model}
Let \(X,Y\) be abelian groups written additively and \(L\) a finite label set. Two indexed families of directions are functions \(a:L\to X\) and \(b:L\to Y\). For a word \(s=(i_1,\ldots,i_m)\) in \(L\), possibly with repetitions, put
\begin{equation}\label{eq:read}
 A_s^a f=2^{-m}\sum_{J\subseteq\{1,\ldots,m\}}
 f\!\left(\sum_{r\in J}a(i_r)\right),\qquad f:X\to\R .
\end{equation}
Write \(A_s^b g\) for the corresponding expression for \(g:Y\to\R\). We use \(A_\varnothing^a f=f(0)\) as notation, but the empty word is not an available query.

A common formula of depth \(k\) is a finite indexed collection of nonempty words \(s_i\) of lengths at most \(k\), with real coefficients \(c_i\), such that
\begin{equation}\label{eq:formula}
 \sum_i c_i A_{s_i}^a f=f(0),\qquad
 \sum_i c_i A_{s_i}^b g=g(0)
\end{equation}
for all \(f,g\). The set of attainable costs \(\sum_i|c_i|\) is denoted \(\mathcal C_k(a,b)\), and its infimum \(\kappa_k(a,b)\) is \(+\infty\) for an empty set. If equal words occur several times, merging them cannot increase the cost. Thus the same infimum results from using one coefficient per distinct word. The set of costs of arbitrary indexed formulas need not be the set of costs of formulas with distinct words. In the finite model the infimum is attained whenever a common formula exists: intersect the feasible affine coefficient space for the finitely many distinct words with a sufficiently large compact \(\ell^1\)-ball. The norm is the exact worst perturbation of that linear formula when each indexed reading has independent error at most one.

Blind determination at depth \(k\) means
\begin{equation}\label{eq:blind}
 \left(A_s^a f=A_s^b g\text{ for all nonempty }s,\ |s|\le k\right)
 \quad\Longrightarrow\quad f(0)=g(0).
\end{equation}
It is equivalent to the existence of a common linear formula by~\cite[Theorem 3.1]{P2}. In the finite observation space the equivalence can also be seen directly: the target functionals are well-defined on both attainable subspaces by comparison with the zero function; agreement on their intersection gives a linear functional on their sum, which extends to the observation space. This addresses exact determination by an arbitrary rule, not optimization over noisy nonlinear rules.

Restrict now to groups of exponent two: \(x+x=0\) for all \(x\). For \(U\subseteq L\) define \(Z_a(U)\) by \(\sum_{i\in U}a(i)=0\). Call the two indexed truth tables \(Z_a,Z_b\) on subsets of sizes at most four the paired short-relation table. A carrier \(T\subseteq L\) gives the system restricted to labels in \(T\). Its card records \(T\) and the two truth tables on subsets of \(T\) of sizes at most four. Two cards are isomorphic if a single bijection of their carriers preserves both tables. Within the same finite \(L\) one can extend such a bijection to a permutation of \(L\). Define the deck \(\mathcal D_d(a,b)\) to be the multiset of card types over all \(T\subseteq L\) with \(|T|\le d\), including the empty one. No global identification of labels among different cards is supplied.

\section{Complete information at depth two}\label{sec:atlas}
For a single indexed family \(a\), a linear observation law of depth two is an identity
\begin{equation}\label{eq:law}
 \sum_i c_i A_{s_i}^a f=\lambda f(0)
 \quad\text{for all }f,\qquad 1\le |s_i|\le2,
\end{equation}
with arbitrary finite indexed collection, coefficients and \(\lambda\in\R\).
\begin{theorem}[Short-relation characterization]\label{thm:atlas}
Let \(a:L\to X\), \(a':L\to X'\) be indexed families in abelian groups of exponent two. Their truth tables \(Z_a,Z_{a'}\) agree on every subset of size at most four if and only if their entire collections of laws~\eqref{eq:law}, with labels and coefficients fixed, agree.
\end{theorem}
\begin{proof}
A word sum in an exponent-two group is the sum over the labels occurring an odd number of times. Hence equality of the sums of two words of lengths at most two is decided by a zero-sum query on at most four labels, by concatenating and deleting pairs of occurrences. The same applies to equality with the empty word.

If the short-relation tables agree, the sets of sums of words of lengths at most two in the two groups are in bijection, and their origins correspond. Given an arbitrary function on \(X'\), transport its values on these word sums back to \(X\) and assign zero elsewhere. This preserves the target and every depth-two reading, since every subword of a short word is short. Reverse the transport to obtain both implications for all laws.

Conversely the point evaluations at sums of short words are expressed in terms of nonempty readings and the target:
\begin{align}\label{eq:points}
 f(a_i)&=2 A_i^a f-f(0),\\
 f(a_i+a_j)&=4 A_{ij}^a f-2 A_i^a f-2 A_j^a f+f(0).\notag
\end{align}
These hold also for \(i=j\). Equality of two short-word sums in the first group therefore yields a law~\eqref{eq:law}. If that law holds in the second group, both corresponding point evaluations agree for every function. Indicator functions force equality of the points. Split any subset of size at most four into two parts of sizes at most two and recover its zero-sum predicate. Reversing the argument gives agreement in both directions.
\end{proof}
\begin{proposition}[Full table suffices]\label{prop:full}
If the full paired short-relation tables of two indexed binary systems are isomorphic by one permutation of the common label set, then they have identical blind determination at depth two and identical sets of feasible costs at depth two, both for arbitrary indexed collections and for collections of distinct words.
\end{proposition}
\begin{proof}
After reindexing, apply Theorem~\ref{thm:atlas} separately to both endpoints. It preserves each pair of identities~\eqref{eq:formula} for every fixed coefficient family. Reindexing by a permutation also preserves distinctness of words and the sum of absolute coefficients. The assertion about blind determination follows from its equivalence to common recovery.
\end{proof}
This characterizes the complete depth-two law spaces of the two endpoints separately, not the intersection of those spaces or a minimal information requirement for one scalar optimum.

\section{The priced binary family}\label{sec:family}
Fix \(n\ge2\), \(I=\{0,\ldots,2n\}\), and let \(e_x\) be the coordinate vectors of \(W=\F^I\). Set \(v_x=\one+e_x\), the vector with a zero at \(x\) and ones elsewhere. The only nonempty square-free zero-sum relation among these vectors is the full set: the sum over \(U\subseteq I\) equals \(\mathbf1_U+(|U|\bmod2)\one\). In particular no nonempty relation has fewer than five distinct terms.

In \(G_n=W\times W\) consider the following directions with formal labels:
\begin{equation}\label{eq:base}
 C_x=(v_x,0),\quad P_i^0=(0,e_i),\quad P_i^1=(v_{t(i)},e_i)
 \quad(x,i\in I),
\end{equation}
where the tail and old head functions are
\begin{equation}\label{eq:tails}
 t(i)=\begin{cases} i,&i\le n,\\ i+1,& n<i<2n,\\0,&i=2n,\end{cases}
 \qquad
 b(i)=\begin{cases} i+1,&i\le n,\\ i,&i>n.\end{cases}
\end{equation}
All \(6n+3\) directions are distinct and nonzero: different tags are in different second coordinates; with a fixed tag the petals differ by the nonzero center, and centers have second coordinate zero. Denote this set \(D_n\), its label set \(L_n=I\sqcup(I\times\{0,1\})\), and the displayed presentation \(a:L_n\to G_n\).

Let \(S\) interchange \(0,n+1\) in \(I\). The permutation
\begin{equation}\label{eq:rho}
 \rho(i)=\begin{cases}i+1,&0\le i<n,\\0,&i=n,\\
 2n,&i=n+1,\\i-1,&n+2\le i\le2n\end{cases}
\end{equation}
satisfies \(t(\rho(i))=S(b(i))\) by substitution in~\eqref{eq:tails}. The marking \(u\) on \(D_n\) is \(u(C_x)=C_{S(x)}\), \(u(P_i^\epsilon)=P_{\rho(i)}^\epsilon\). Both endpoint direction sets are exactly \(D_n\). A marking specifies the second labeling \(u\circ a\), not an additive extension of \(u\).

For \(0\le h\le n-2\), let \(\tau_h\) interchange \(n\) and \(2n-h\), put \(\rho_h=\rho\circ\tau_h\), and define
\begin{equation}\label{eq:twist}
 r_h(C_x)=C_{S(x)},\qquad r_h(P_i^\epsilon)=P_{\rho_h(i)}^\epsilon .
\end{equation}
Its head function is \(b_h=b\circ\tau_h\); in particular \(t(\rho_h(i))=S(b_h(i))\).

For such a marking the directed graph on \(I\) has one edge of each index \(i\), from \(t(i)\) to \(S^{-1}(t(\rho_h(i)))=b_h(i)\). For \(u\) the head is \(b\). The two paths for \(u\), from \(0\) to \(n+1\), have edge lists \((0,1,\ldots,n)\) and \((2n,2n-1,\ldots,n+1)\). For \(r_h\) the heads at the two transposed indices exchange, and all others are unchanged. The new edge lists are
\begin{equation}\label{eq:paths}
 (0,1,\ldots,n,2n-h-1,\ldots,n+1),
 \qquad (2n,2n-1,\ldots,2n-h).
\end{equation}
They have disjoint interiors and cover the graph. Their lengths are \(\ell=2n-h\) and \(m=h+1\), both positive with \(\ell>m\). Indeed the first visits the initial increasing range of vertices and then descends from \(2n-h\) to \(n+1\); the second visits the complementary upper range from \(0\) to \(n+1\). No edge in either graph is a loop, including \(h=0\).

\begin{lemma}[The two exact global prices]\label{lem:prices}
The two markings have minimum common recovery depth two. Their attained depth-two optima are
\begin{equation}\label{eq:prices}
 z=10n+3,\qquad w=\frac{10n+3}{2n-2h-1}.
\end{equation}
Here \(5<w<z\) and \(z/w=2n-2h-1\). The individual systems also have minimum depth two and depth-two optimum \(5\).
\end{lemma}
\begin{proof}
The exact fork formula~\cite[Lemma 6.2 and Theorem 6.3]{P2} applies to the marked vectors~\eqref{eq:base} when the entire marked graph comprises two internally disjoint paths with common endpoints and positive lengths \(\ell>m\): the attained optimum is
\[
 \frac{5(\ell+m)-2}{\ell-m}.
\]
The construction is in exactly that marked class. The lengths sum to \(2n+1\), with respective differences \(1\) and \(2n-2h-1\); this gives~\eqref{eq:prices}. The term \(-2\) is the cancellation at the shared source in the previous theorem, not an independent edge fare. The strict inequalities hold because \(3\le 2n-2h-1\le2n-1\).

At depth one the nonzero direction values can be varied independently to force every grouped singleton coefficient to vanish. Thus neither single-system nor common recovery is possible at depth one. The triangle \(P_i^0+P_i^1=C_{t(i)}\) gives the single-system formula of cost \(5\), and the lower bound for nonzero binary directions is~\cite[Lemma 4.2]{P2}. The single marginal sets are all \(D_n\).
\end{proof}

\section{Rigidity in the two relation lists}\label{sec:rigid}
A two-relation endomorphism for a marking \(r:D_n\to D_n\) is a self-map of \(D_n\) preserving both ternary relations \(x+y=z\) and \(r(x)+r(y)=r(z)\). A compatible morphism to a system \(D'\subseteq G'\), \(r':D'\to H'\) consists of additive maps \(\alpha:G_n\to G'\) and \(\beta:G_n\to H'\) with \(\alpha(D_n)\subseteq D'\) and \(r'\alpha(x)=\beta r(x)\) for \(x\in D_n\). A reverse morphism interchanges the systems.
\begin{lemma}[Indecomposability of the direction set]\label{lem:split}
If an additive map \(p:G_n\to G_n\) sends each direction to itself or zero, it either kills every direction or fixes every direction.
\end{lemma}
\begin{proof}
Apply \(p\) to the full relation of the centers. The unique nonempty square-free zero-sum relation among the \(v_x\) forces all or none of the centers to be fixed. Each equation \(P_i^0+P_i^1=C_{t(i)}\) forces both petals to follow the same choice: they are distinct, nonzero, and neither is a center. Thus the direction set does not split into two nonempty parts lying wholly in separate direct summands. This does not exclude abstract direct decompositions of the ambient vector space. In fact, the displayed directions span only the even-parity subspace in the first coordinate times the whole second coordinate.
\end{proof}

\begin{lemma}[Two-relation rigidity]\label{lem:rigid}
For either \(r=u\) or \(r=r_h\), no three-term relation in \(D_n\) is preserved by \(r\). Every two-relation endomorphism fixes all centers and maps each petal pair onto itself, possibly exchanging its two members.
\end{lemma}
\begin{proof}
If a pair sums to a direction, its tags must coincide or one term must be a center. Two centers cannot sum to a direction by the short-relation property of \(v_x\); different nonzero tags cannot give a direction. A center with a petal can have sum in \(D_n\) only when that center is its tail. Such a mixed relation cannot remain a relation after \(r\), since this would equate the tail and head. The sum of opposite petals on both endpoints corresponds to different centers, since head and tail differ. Thus no three-term relation is preserved by \(r\).

Let \(F\) preserve both relation lists and write \(q(i)\) for the head (either \(b(i)\) or \(b_h(i)\)). Apply \(F\) to the two relations of a petal pair:
\[
 P_i^0+P_i^1=C_{t(i)},\qquad
 r(P_i^0)+r(P_i^1)=r(C_{q(i)}).
\]
The image pair sums to a direction on each endpoint. The tag analysis, using the impossibility of a mixed pair on both sides, forces it to consist of opposite petals of an edge \(f(i)\). Hence
\[
 F(C_{t(i)})=C_{t(f(i))},\qquad F(C_{q(i)})=C_{q(f(i))}.
\]
Every center is incident to some edge, giving an endomorphism of the directed two-path graph.

Let the two path lengths be \(\ell>m>0\). On the long path give the vertex at position \(k\) height \(mk\); on the short path give it height \(\ell k\). Heights agree at the two endpoints and are between \(0\) and \(m\ell\). Each edge increases height by \(m\) or \(\ell\). The image of the long path has \(\ell\) edges, each increasing height by at least \(m\); hence it runs from \(0\) to \(m\ell\) using only long edges. This fixes those edges in order. The image of the short path has the now fixed endpoints; its \(m\) edges each increase height by at most \(\ell\), so all must be short edges in order. All vertices and edges are fixed. Thus every center is fixed and each petal pair is preserved, with at most its two members exchanged.
\end{proof}

\begin{proposition}[No smaller two-way additive model]\label{prop:nofold}
For either marked system, any target with finite direction set admitting compatible morphisms in both directions has at least \(6n+3\) directions. In particular no compatible retraction onto fewer directions exists.
\end{proposition}
\begin{proof}
Compose the two morphisms on the two endpoint groups. The first composite restricted to \(D_n\) preserves both relation lists, by additivity at the first endpoint and by additivity at the second together with the commuting identities. Lemma~\ref{lem:rigid} makes the composite bijective on \(D_n\). Thus the outgoing first map is injective there, proving the size bound. An unrelated system having the same scalar cost is not excluded.
\end{proof}

\section{Matching the local cards}\label{sec:cards}
We now prove equality of the decks, with a stronger statement: a single pairing of all carriers, each related by one label permutation and two ambient linear automorphisms. Put \(a_0=n-h\). For \(0\le j\le h\) define permutations \(E_j,V_j\) by disjoint transpositions
\begin{align}\label{eq:cuts}
 E_j &: a_0+k\longleftrightarrow2n-k &&(j<k\le h),\\
 V_j &: a_0+k\longleftrightarrow2n+1-k &&(j<k\le h).\notag
\end{align}
Unspecified indices are fixed. The label permutation \(\pi_j\) sends center \(x\) to \(V_j x\), petal \(P_i^\epsilon\) to \(P_{E_j i}^\epsilon\). It is an involution.

For an integer \(x\), write \(x_+=\max(x,0)\). Define the layers
\begin{equation}\label{eq:layers}
 s(i)=\begin{cases}(i-a_0)_+,&i\le n,\\2n-i,&i>n,\end{cases}
 \quad
 \mu(x)=\begin{cases}(x-a_0-1)_+,&x\le n,\\2n-x,&x>n.\end{cases}
\end{equation}
Each swapped edge pair has layer \(k\), each swapped center pair layer \(k-1\). Assign colors, not part of the card, by
\begin{equation}\label{eq:color}
 \chi(P_i^0)=3s(i),\quad
 \chi(P_i^1)=3s(i)+1,\quad
 \chi(C_x)=3\mu(x)+2 .
\end{equation}
Thus \(\pi_j\) preserves colors.
\begin{lemma}[Cut identities]\label{lem:cuts}
For \(0\le j\le h\),
\begin{align}\label{eq:cut-id}
 t(E_ji)&=V_jt(i)&&\text{for all }i,\\
 b_h(E_ji)&=V_jb(i)&&\text{if }s(i)\ne j.\notag
\end{align}
If \(j<h\), then
\begin{equation}\label{eq:hinge}
 b_h(E_ji)=V_{j+1}b(i)\quad\text{for all }i,\qquad
 V_{j+1}x=V_jx\quad\text{if }\mu(x)\ne j.
\end{equation}
\end{lemma}
\begin{proof}
For a swapped pair \(a_0+k,2n-k\) with \(k>j\ge0\), the tails are precisely \(a_0+k,2n+1-k\) in~\eqref{eq:cuts}. All other tails are fixed by \(V_j\), proving the first identity.

For the heads it suffices to check the two edge ranges \(a_0+k,2n-k\), \(0\le k\le h\). Their old heads are \(a_0+k+1,2n-k\); the new heads are unchanged except at \(k=h\), where they exchange. For \(j<h\) the complete table is
\[
\begin{array}{c|cc}
 & b_h(E_j(a_0+k)) & b_h(E_j(2n-k))\\ \hline
 k\le j & a_0+k+1 & 2n-k\\
 j<k<h & 2n-k & a_0+k+1\\
 k=h & n+1 & 2n-h
\end{array}
\]
These are precisely the actions of \(V_{j+1}\) on the old heads. Outside these ranges both the relevant edges and heads are fixed. Moreover \(V_j,V_{j+1}\) differ only on \(a_0+j+1,2n-j\), which have center layer \(j\), proving the last identity of~\eqref{eq:hinge}. The only old heads in that pair come from \(k=j\); this proves the second identity of~\eqref{eq:cut-id} for \(j<h\). If \(j=h\), then \(E_h=V_h=\mathrm{id}\), and the only heads that change are those at indices \(n\) and \(2n-h\), both of edge layer \(h\). This proves the remaining case.
\end{proof}

For permutations \(U,V\) of \(I\), let \(M(U,V)\) be the linear automorphism of \(G_n\) permuting the first and second coordinate vectors by \(U,V\). It sends \(C_x\) to \(C_{Ux}\) and the pure tag \(P_i^0\) to \(P_{Vi}^0\); it sends \(P_i^1\) to \(P_{Vi}^1\) if \(t(Vi)=Ut(i)\). Thus
\begin{equation}\label{eq:A}
 A_j=M(V_j,E_j)
\end{equation}
realizes \(\pi_j\) on all source labels by~\eqref{eq:cut-id}. On the target side put
\begin{equation}\label{eq:B}
 B_{j,k}=M(S V_k S^{-1},\rho_h E_j\rho^{-1}).
\end{equation}
It sends the target center \(u(C_x)\) to \(r_h(C_{V_kx})\). It always matches \(u(P_i^0)\) with \(r_h(P_{E_ji}^0)\). For bit one, compatibility requires
\[
 S V_k S^{-1}(t(\rho i))=t(\rho_h E_j i).
\]
Since \(t\rho=S b\) and \(t\rho_h=S b_h\), this says exactly \(V_k b(i)=b_h(E_j i)\).

There is one further linear automorphism of \(G_n\):
\begin{equation}\label{eq:shear}
 J(x,y)=\left(x+\sum_{i\in I}y_i v_{t(i)},\,y\right).
\end{equation}
We have \(J^2=\mathrm{id}\) by characteristic two. It fixes every center and exchanges the two petals of each pair.
\begin{theorem}[Multiplicity-preserving local conjugacy]\label{thm:local}
Let \(0\le h\le n-2\) and \(0\le d\le3h+1\). There is a size-preserving involution \(\Phi\) on the subsets \(T\subseteq L_n\) of size at most \(d\) such that for each \(T\) there exist one label permutation \(\pi\) and two linear automorphisms \(A,B\) of \(G_n\) with
\begin{equation}\label{eq:match}
 \begin{gathered}
 \Phi(T)=\pi(T),\qquad A(a(i))=a(\pi i)\quad(i\in L_n),\\
 B(u(a(i)))=r_h(a(\pi i))\quad(i\in T).
 \end{gathered}
\end{equation}
In particular \(\mathcal D_d(a,u\circ a)=\mathcal D_d(a,r_h\circ a)\).
\end{theorem}
\begin{proof}
Each \(T\) with \(|T|\le d\) omits a color in \(\{0,\ldots,d\}\). Choose the least missing color as a function solely of the set of colors occurring in \(T\), and write \(q=3j+r\) with \(r\in\{0,1,2\}\). Then \(j\le h\). Put \(\Phi(T)=\pi_j(T)\). The permutation preserves colors and is an involution, so applying the rule twice chooses the same missing color and recovers \(T\). This is therefore a genuine pairing of carriers, with their multiplicities.

In all three cases take \(A=A_j\), \(\pi=\pi_j\).
\smallskip

\noindent\emph{Case \(r=1\).} There are no bit-one petals of edge layer \(j\) on \(T\). Use \(B=B_{j,j}\). The centers and pure tags match as above, and each bit-one petal in \(T\) has \(s(i)\ne j\), so matches by~\eqref{eq:cut-id}.

\smallskip
\noindent\emph{Case \(r=0\).} There are no bit-zero petals of layer \(j\) on \(T\). Use \(B=J\circ B_{j,j}\circ J\). The first shear exchanges the bit of every target petal and keeps the center, so the only petals at layer \(j\) present at the intermediate step are pure tags. The preceding argument applies there. The final shear restores each bit, and centers are unaffected by both shears.

\smallskip
\noindent\emph{Case \(r=2\).} Since \(q\le d\le3h+1\), we have \(j<h\). The missing labels are centers of center layer \(j\). Take \(B=B_{j,j+1}\). The head identity~\eqref{eq:hinge} holds for every edge, so all petals match. For each center in \(T\) its layer differs from \(j\); hence \(V_{j+1}x=V_jx\) by~\eqref{eq:hinge} and it has the required image.

The two maps in each case are linear automorphisms, satisfying~\eqref{eq:match}. Linearity and invertibility preserve the zero-sum predicates on every subset of \(T\) on both endpoints. In particular one permutation preserves both short tables, and the carrier pairing preserves the multiplicities of all card types.
\end{proof}

\section{All local depths versus the global price}\label{sec:all}
The preceding theorem gives more than equal decks: all actual observations on paired cards can be interchanged by pulling functions back through \(A,B\).
\begin{lemma}[All-depth transfer]\label{lem:transfer}
For \(T,T'=\Phi(T)\) in Theorem~\ref{thm:local}, the restricted systems \(a|_T,u\circ a|_T\) and \(a|_{T'},r_h\circ a|_{T'}\) have equal sets of all feasible costs \(\mathcal C_k\) and equivalent blind determination for every \(k\ge0\), for the same carrier pairing independently of \(k\).
\end{lemma}
\begin{proof}
For each word over \(T\), the sums of all its subwords are carried by \(A\) to corresponding sums over \(T'\). By~\eqref{eq:match} the same holds on the other endpoint with \(B\). Pulling arbitrary real functions back along the two automorphisms preserves both origins, each reading, the coefficient and word length. The inverse automorphisms give the reverse transfer. Each exact formula has an identical-cost formula on the other card, and blind determination transfers in both directions. This includes empty cards and depths at which formulas do not exist.
\end{proof}
Call two systems locally indistinguishable up to \(d\) when there is a size-preserving involutive pairing of small carriers, preserving both short tables on paired cards and all-depth blind predicates and cost sets. Theorem~\ref{thm:local} and Lemma~\ref{lem:transfer} establish this with explicit ambient linear witnesses. Local indistinguishability supplies no global label matching between different cards.

\begin{theorem}[Quantitative local--global separation]\label{thm:main}
For integers \(h,j\ge0\) put \(n=h+j+2,\ d=3h+1,\ R=2j+3\).
There are two bijective markings of the same finite binary direction set of cardinality \(N=2d+3R+4\), with the following properties.
\begin{enumerate}
 \item They are locally indistinguishable up to \(d\), with the same multiplicity-preserving pairing at every query depth, and indeed two ambient linear automorphisms on each pair of carriers.
 \item Both have minimum common recovery depth two. Their exact attained global prices are \(10n+3\) and \((10n+3)/R\), both strictly greater than \(5\), with ratio \(R\). All marginal systems are identical and have depth-two price \(5\).
 \item Their full paired short-relation tables are not isomorphic. Neither system has a smaller equivalent finite direction set under compatible additive morphisms in both directions. The common set is indecomposable in the sense of Lemma~\ref{lem:split}, and neither marking preserves a three-term relation.
\end{enumerate}
\end{theorem}
\begin{proof}
Use~\eqref{eq:base}--\eqref{eq:twist}. The inequality \(h+2\le n\) holds; Theorem~\ref{thm:local} and Lemma~\ref{lem:transfer} give the first assertion. Lemma~\ref{lem:prices} supplies prices and depths. Substitute \(n=h+j+2\) to obtain \(2n-2h-1=2j+3=R\) and
\[
 6n+3=6h+6j+15=2d+3R+4 .
\]
The different global costs forbid isomorphism of the full tables by Proposition~\ref{prop:full}, and the rigidity claims follow from Lemmas~\ref{lem:split},~\ref{lem:rigid} and Proposition~\ref{prop:nofold}.
\end{proof}
\begin{proposition}[Near-half retention]\label{prop:half}
For every real \(M\), positive real \(\varepsilon\), and integer \(H\ge0\), there exist systems as in Theorem~\ref{thm:main} with
\begin{equation}\label{eq:half}
 d>H,\qquad R>M,\qquad \frac{N}{2+\varepsilon}<d<\frac{N}{2}.
\end{equation}
\end{proposition}
\begin{proof}
First choose \(j\ge0\) so that \(R=2j+3>M\). Then choose \(h\ge0\) so that \(d=3h+1>H\) and \(3R+4<\varepsilon d\). Now \(N=2d+3R+4\) gives the inequalities. For example \(h=100,j=2\) gives \(n=104,d=301,N=627\); the global prices are \(1043\) and \(149\) with ratio \(7\), although all carriers of size at most \(301\) match at every depth.
\end{proof}
\begin{theorem}[No uniform multiplicative estimator]\label{thm:barrier}
Let \(B\ge1\), \(\varepsilon>0\) and \(H\ge0\). Suppose a procedure takes as input the underlying direction system, its size, the cutoff \(d\), and a marking, but gives the same real output on markings locally indistinguishable up to \(d\). Then two such markings exist, with the same base and \(d>H\) satisfying \(N<(2+\varepsilon)d\), for which the procedure fails to estimate at least one global depth-two price within a factor \(B\).
\end{theorem}
\begin{proof}
Choose the pair in Proposition~\ref{prop:half} with \(R>B^2\). The procedure has common output \(t\). If \(t\) were a factor-\(B\) estimate for both positive prices \(z,w\), then \(z\le Bt\le B^2w\), contradicting \(z/w=R>B^2\).
\end{proof}
\medskip
\noindent\emph{Why the all-depth assertion matters.}
For these examples, the depth-two common formula cannot be supported on a small carrier. To see this, first consolidate repeated words, combine each off-diagonal pair with its reversal, and combine each diagonal pair with the corresponding singleton query. In the coefficient equations for point evaluations, every two-letter coefficient except those of opposite petals must vanish: sums of two centers are unique nondirections; a center with a petal is a direction only at the tail or head of its edge, so is a unique nondirection on the other endpoint; and petals of distinct edges have different tags and give unique sums on at least one endpoint, since two distinct edges cannot have both endpoints equal. For the surviving pair of edge \(i\), write its coefficient as \(-2x_i\). The two petal singleton coefficients must both be \(x_i\), and the center singleton coefficients must be the corresponding outgoing and incoming sums. Thus \(x_i\) is a conserved signed flow with \(\sum_i x_i=1\). On the two routes its values are respectively \(1/(\ell-m)\) and \(-1/(\ell-m)\). Every petal and every internal center has a nonzero coefficient. Hence the support contains \(6n+1=N-2\) labels; in particular the small cards in Theorem~\ref{thm:local} admit no common depth-two formula.

The higher-depth local information need not be vacuous. For one edge, let \(P,Q\) be the two petal averaging operators and \(A,B\) the two corresponding center averaging operators, at the tail and head. Products denote concatenated words. Put \(U=P+Q-2PQ\). On the first endpoint \(U=I-A\), and on the second \(U=I-B\), since the sum of the two petals is the appropriate center. All these operators commute and are idempotent except possibly their displayed linear combinations. Substituting either identity and using \(A^2=A\), \(B^2=B\) shows that
\[
 U+A+B-U(A+B)-AB=I
\]
at both endpoints. This is a common depth-three formula on four labels, with coefficient norm at most \(15\). It also shows why the unbounded global gap asserted in Theorem~\ref{thm:main} is specifically at depth two, not at every higher depth.

The input may therefore include the entire underlying binary direction set and the multiset of restricted card types equipped with their feasible cost sets and blind determination predicates at every depth, provided the output is invariant under the pairing specified above. The theorem concerns the scalar global price of exact common formulas. A procedure given the complete indexed second marking is not subject to this restriction.

\section{Relation to reconstruction and scope}\label{sec:discussion}
The classical graph deck is a multiset of induced subgraph types. Spinoza and West~\cite{SW} study equal decks of graphs of maximum degree two with long paths and cycles and determine reconstruction thresholds in that class. N\'ydl's two-tree construction (see Kostochka and West~\cite[Theorem 5.1]{KW}) gives two nonisomorphic trees on \(2k\) vertices with equal \(k\)-decks. More generally, reconstruction from smaller cards is developed in~\cite{GJST}. The local indistinguishability of redistributed path lengths is therefore not itself new. The two-path graphs here even have the same underlying undirected cycle if orientations and distinguished endpoints are forgotten.

The relational setting is related to the theorem of Lov\'asz~\cite{Lovasz}, characterizing finite relational structures by all finite-source homomorphism counts; bounded-complexity variants are developed in~\cite{DJR}. Our input differs: it consists of induced carriers of bounded cardinality, with two zero-sum predicates on the same labels, augmented by full restricted recovery behavior. It does not supply all finite-source homomorphism counts. The two-relation rigidity here is a specific endomorphism statement, not the assertion that an ordinary Cayley graph has no proper core.

The minimum coefficient norm is an elementary finite optimal-recovery quantity (cf.~\cite{EF}). Our contribution is not a new general minimax algorithm or elementary linear duality theorem. It is the simultaneous occurrence of the same explicit binary base, two-endpoint conjugacy on a multiplicity-preserving deck, rigid global relation lists and a precise unbounded gap in the optimal global norm. The two path lengths account for the price by the prior formula in~\cite{P2}; their invisibility in the simultaneous paired observations is proved by the missing-color argument and the shear.

The relation \(N=2d+3R+4\) is an exact parameter identity for this construction, not a claim of universally minimal \(N\) or a best possible ratio for arbitrary systems. We do not assert that one half is a sharp reconstruction threshold. The obstruction is to estimation from the specified restricted data, not to knowledge of the compatible global labeling. Determining which additional information between cards is sufficient to control stability remains open.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}

%% file: preamble.tex
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\else
  \usepackage{fontspec}
  \XeTeXlinebreaklocale "zh"
\fi
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]